\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=30mm,top=27mm,bottom=29mm]{geometry}
\usepackage{mathtools,amssymb,amsthm,microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[bookmarksnumbered,colorlinks,linkcolor=MidnightBlue,
  citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Quadratic generation for representable matroids},
  pdfauthor={Michał Lasoń and Mateusz Michałek}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Quadratic generation for representable matroids}
\author{Micha{\l} Laso\'n}
\address{Institute of Mathematics of the Polish Academy of Sciences,
ul.~\'Sniadeckich~8, 00-656 Warszawa, Poland}
\email{michalason@gmail.com}
\author{Mateusz Micha{\l}ek}
\address{University of Konstanz, Fach D 197, 78457 Konstanz, Germany}
\email{mateusz.michalek@uni-konstanz.de}
\thanks{Micha{\l} Laso\'n was supported by grant no.\ 2019/34/E/ST1/00087 from National Science Centre, Poland.}
\thanks{Mateusz Micha{\l}ek was supported by the Deutsche Forschungsgemeinschaft
(DFG, German Research Foundation), project number 580118961.}
\date{}
\begin{document}
\begin{abstract}
We prove that the toric ideal of every representable matroid is generated
by quadrics, as conjectured by White. For these matroids we also prove
Laso\'n's common-basis conjecture for partitions into three or more bases.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Let $K$ be a field. Suppose that $3r$ labelled vectors in $K^r$ are partitioned into
three bases in two different ways. Can we pass from one partition
to the other by the following move? Keep one basis and repartition
the remaining $2r$ vectors into two bases. We may choose a different
basis to keep at each step. The labels distinguish even equal vectors.

We show that the answer is yes. This gives generators for the toric
ideal of every matroid representable over $K$.

Let $M$ be a matroid on a finite set $E$ with set of bases
$\mathfrak B$. Its \emph{toric ideal} $I_M$ over a field $k$
is the kernel of
\[
 k[y_B : B\in\mathfrak B]\longrightarrow k[t,x_e : e\in E],
 \qquad y_B\longmapsto t\prod_{e\in B}x_e .
\]
In positive rank we can omit $t$ without changing the kernel.
The coefficient field $k$ is independent of the representation
field $K$.

\begin{theorem}[Quadratic generation]\label{intro:quadrics}
Let $M$ be a matroid representable over a field $K$.
Over every field $k$, the ideal $I_M$ is generated by the binomials
\[
             y_{B_1}y_{B_2}-y_{D_1}y_{D_2}
\]
where $B_1,B_2,D_1,D_2\in\mathfrak B$ and
$B_1\cup B_2=D_1\cup D_2$ as multisets.
\end{theorem}

White introduced the basis monomial ring in~\cite{White77}. Two
monomials of the same degree have the same image precisely when their
bases use each element with the same multiplicity. A move given by
a quadric thus replaces two bases by any pair with the same multiset
union. White conjectured that these moves suffice for every matroid,
or in his terminology, that every matroid belongs to the class
$\mathrm{TE}(3)$~\cite[Conjecture~12]{White80}. Sturmfels stated the
conjecture in its algebraic form~\cite[Conjecture~2.18]{Sturmfels97}.

Over an algebraic closure of $K$, consider the diagonal torus orbit
of the row space of a matrix of full row rank representing $M$.
Its nonzero Pl\"ucker coordinates are the basis monomials scaled by the corresponding
maximal minors~\cite{GGMS87}, \cite[Proposition~13.12]{MS21}.
In the coordinate subspace indexed by
the bases, Theorem~\ref{intro:quadrics} therefore gives quadratic
generators for the ideal of the orbit closure, as asked in the first
part of~\cite[Conjecture~13.16]{MS21}.

\subsection{Three bases and two deletions}
Following Blasiak~\cite{Blasiak08}, the \emph{$j$-base graph} of $M$
has as vertices the unordered partitions of $E$ into $j$ bases.
In rank zero we allow $j$ empty parts. Two distinct partitions are
adjacent if they share a basis. For $j\ge3$, write $\mathsf W_j$
for the assertion that this graph is connected whenever it is
nonempty. For $j=3$ adjacency is exactly the move in our opening
question.

\begin{theorem}[Three bases, $\mathsf W_3$]\label{intro:cubic}
If the ground set of a representable matroid can be partitioned into
three bases, then its $3$-base graph is connected.
\end{theorem}

Suppose instead that deleting either of two elements leaves a set
that partitions into $j$ bases of $M$. The first author asked whether the
two partitions can be chosen to share a basis~\cite[Conjecture~2.5]{Lason21}.
For $j\ge2$ denote this assertion by $\mathsf B_j$.

\begin{theorem}[Common basis]\label{intro:marked}
Let $j\ge3$ and let $M$ be a representable matroid on
$U\sqcup\{x,y\}$. If $U\cup\{x\}$ and $U\cup\{y\}$ each admit a
partition into $j$ bases of $M$, then these partitions can be chosen
to share $j-2$ bases.
\end{theorem}

The bound $j\ge3$ for one common basis is sharp. Kang gave a binary
counterexample to $\mathsf B_2$ in rank four~\cite{Kang26}, and Ercan constructed such
examples in every higher rank~\cite[Theorem~14.1]{Ercan26}.
For arbitrary matroids of rank $r$ the first author proved
$\mathsf B_j$ for $j\ge2^{r-1}+1$~\cite[Proposition~2.7]{Lason21}.
Ercan proved $\mathsf B_3$ through rank five and $\mathsf B_j$
whenever $3j\ge2r$ or both $j\ge5$ and $3j\ge2r-2$
\cite[Theorem~12.1 and Corollary~13.8]{Ercan26}.

\subsection{The proof}
To see where the representation enters, order the $3r$ labels in
$E$ and write the vectors as columns $v_i$. Introduce indeterminates
$\alpha_i,\beta_i,\gamma_i$ at each label $i$, writing
$\alpha,\beta,\gamma$ for the respective families.
Consider the determinant
\begin{equation}\label{eq:three-block}
      F(\alpha,\beta,\gamma)=
      \det\left[\begin{matrix}
        \alpha_i v_i\\ \beta_i v_i\\ \gamma_i v_i
      \end{matrix}\right]_{i\in E}.
\end{equation}
Its monomials correspond to the ordered partitions into three bases.
Their coefficients are the signed products of the three corresponding
minors.

Adding a multiple of the first block of rows to the third leaves
the determinant unchanged. It also preserves the sum of the terms
in any one component of the $3$-base graph. Indeed, the operation
leaves the middle variables untouched, and fixing the middle basis
determines the component. Our main algebraic result,
Theorem~\ref{thm:coefficient}, shows that such a sum comes from
evaluating a single alternating $r$-form on $K^r$ in place of
the minors of the third block. Since these forms are
multiples of the determinant, there can be only one component.

To prove the theorem we fix one argument at a time. This gives
local alternating forms which we must combine into a single form.
We use covectors supported on flats of a matroid to describe how
these local forms can vary while keeping their prescribed values.
A covector supported on a flat vanishes on all vectors labelled
outside that flat.
In characteristic two a difficulty arises already for
bilinear forms. The linear coefficient in the row operation gives
symmetry, while the quadratic coefficient forces the diagonal to
vanish.

To pass to higher degrees, fix a field $K$ and consider the
assertions for all $K$-representable matroids in all ranks. For
$j\ge3$ we prove
\[
            \mathsf W_j\ \Longrightarrow\ \mathsf B_j\ \Longrightarrow\ \mathsf W_{j+1}.
\]
If two deletions violate $\mathsf B_j$, replacing the two marked
vectors by their sum gives a matroid with a disconnected $j$-base
graph. For the second implication we apply $\mathsf B_j$ in
minors along an edge path in a polytope. Starting at $j=3$ gives
connectivity in every higher degree, and Blasiak's reduction
\cite[Proposition~2.1]{Blasiak08} gives quadratic generation.
We give these deductions in Sections~\ref{sec:cubic}
and~\ref{sec:degrees} before proving the alternating-form criterion.

\subsection{Quadrics and symmetric exchanges}
White also asked whether it suffices to exchange a single element of
one basis with a single element of another. Let $J_M$ be the ideal
generated by the binomials of these \emph{symmetric exchanges}.
The equality $J_M=I_M$ means that in each degree symmetric exchanges
connect any two multisets of bases with the same multiset union.
This is the defining property of White's class $\mathrm{TE}(2)$. His strongest conjecture
asks for this connectivity for ordered lists of bases, the class
$\mathrm{TE}(1)$. We compare the three versions
in~\cite[\S4]{LM14}.

Larson constructed a binary matroid of rank nine on eighteen elements
with $J_M\ne I_M$~\cite[Example~1.4 and Theorem~1.5]{Larson26}.
Its elements come in nine pairs. A partition into two bases separates
three, seven or nine of the pairs, and all three counts occur. A single
symmetric exchange changes the count by at most two, so no sequence
of such exchanges can take the count from three to seven. Ercan proved
that for this matroid $J_M$ together with one additional quadric
generates $I_M$
\cite[Theorem~C]{Ercan26}.

White proved the ordered exchange conjecture for series-parallel
networks~\cite{White80}. Early results on pairs of bases include
spanning trees~\cite{FRS85} and transversal matroids~\cite{Farber89}.
Blasiak proved $J_M=I_M$ for graphic matroids~\cite{Blasiak08},
hence also for cographic matroids by duality~\cite{Hoch12}.
Kashiwabara proved it in rank at most three~\cite{Kas10}.
We proved the ordered version for strongly base orderable matroids,
including gammoids~\cite[Theorem~2 and Corollary~14]{LM14}.
McGuinness proved $J_M=I_M$ for linear frame matroids~\cite{McG20}.
Bonin proved the ordered version for sparse paving matroids~\cite{Bon13},
and Yu and Yuen proved it for all paving matroids~\cite{YY25}.
For sparse paving matroids, Han, Micha{\l}ek and Weigert gave another
proof of $J_M=I_M$~\cite[Corollary~2.17]{HMW25}.
For split and regular matroids, results on pairs of
bases~\cite{BS24,BMS26} preceded Ercan's proof for lists of arbitrary
length in both classes~\cite[Theorem~A]{Ercan26}. Bai and Zhang
independently proved the split case~\cite[Theorem~1]{BZ26}.

For arbitrary matroids we proved that $J_M$ and $I_M$ agree in all
sufficiently high degrees~\cite[Theorem~3]{LM14}. The first author
showed that the threshold can be chosen uniformly in each
rank~\cite[Theorem~5.1]{Lason21}.

Requiring a quadratic Gr\"obner basis is stronger than requiring
quadratic generation. Even the Fano matroid has no such basis, as
shown independently in~\cite{DFMR26,BCLLM26}.

\section{The determinant criterion for vectors}\label{sec:coefficient-statement}

Let $v_i$, $i\in I$, be $2n+m$ vectors in an $n$-dimensional
$K$-space $L$, with $m\ge1$. Fix coordinates on $L$ and order $I$,
using the induced order on subsets. As in~\eqref{eq:three-block},
take independent indeterminates $\alpha_i,\beta_i,\gamma_i$.
Write $\gamma_T=\prod_{i\in T}\gamma_i$ and similarly for $\alpha,\beta$.
For each $m$-set $T\subseteq I$ put
\[
 C_i=\binom{\alpha_i v_i}{\beta_i v_i},\qquad C_S=(C_i)_{i\in S},
 \qquad \Delta_T=\epsilon(I\setminus T,T)\det C_{I\setminus T}.
\]
Here $\epsilon$ is the sign of the permutation listing
$I\setminus T$ first and $T$ last. Call $T$ \emph{eligible} if its complement
splits into two bases. Equivalently $\Delta_T\ne0$, since each
ordered split $A\sqcup B$ into bases gives a distinct monomial
$\alpha_A\beta_B$.

Alternating forms are multilinear and vanish on repeated arguments.
This implies skew-symmetry (a transposition negates the value),
but the converse can fail in characteristic two.

\begin{theorem}[Alternating forms from complementary minors]\label{thm:coefficient}
Suppose some $m$-set is eligible. Assign a scalar $x_T\in K$ to
each $m$-set and put
\[
 G(\alpha,\beta,\gamma)=\sum_{|T|=m}x_T\Delta_T\gamma_T.
\]
For a new indeterminate $\lambda$ the following are equivalent
(all identities are formal over $K$).
\begin{enumerate}
\item Both substitutions $\gamma\mapsto\gamma+\lambda\alpha$ and
      $\gamma\mapsto\gamma+\lambda\beta$ preserve $G$.
\item In $G(\alpha,\beta,\gamma+\lambda\alpha)$ the coefficients of
      $\lambda^j$ vanish for $1\le j\le\min(2,m)$.
\item Some alternating $m$-form $\Omega$ on $L$ satisfies
      $x_T=\Omega((v_i)_{i\in T})$ for all eligible $T$.
\end{enumerate}
\end{theorem}

We first apply the theorem when $m=n$, so that $\Omega$ is a
multiple of the determinant. The proof in
Sections~\ref{sec:coefficient-proof}--\ref{subsec:ext-zero}
will allow a subspace at each label.

\section{The cubic case}\label{sec:cubic}

\begin{proof}[Proof of Theorem~\ref{intro:cubic}]
In rank zero the graph has a single vertex. Otherwise write $r$ for
the rank, order the $3r$ labels in $E$, and let $v_i\in K^r$ be the
representing columns. In~\eqref{eq:three-block} each ordered
partition into bases contributes one term with nonzero coefficient.
Its monomial records which labels occur in each part, so distinct
ordered partitions give distinct monomials in every characteristic.

Fix a component $\mathcal C$. Let $G$ be the sum of the terms of
$F$ belonging to the partitions in $\mathcal C$, in all orders.
For each $r$-set $B$ put $\chi(B)=1$ if $B$ occurs in a partition
in $\mathcal C$, and $\chi(B)=0$ otherwise. All partitions containing
$B$ lie in the same component, since they share $B$.
For a monomial $u$ in a specified family of variables, $[u]P$
denotes its coefficient in $P$ expanded in that entire family.
This coefficient may be a polynomial in the other variables.
Thus
\[
    [\beta_B]G=\chi(B)[\beta_B]F,\qquad
    [\gamma_B]G=\chi(B)[\gamma_B]F .
\]
The first equality shows that $\gamma\mapsto\gamma+\lambda\alpha$
preserves $G$. Indeed, this substitution preserves $F$ by row
operations and commutes with taking coefficients in $\beta$.

The second equality gives the data of Theorem~\ref{thm:coefficient}
with $I=E$ and $n=m=r$. For an $r$-set $T$ put $d_T=\det(v_i:i\in T)$.
Expansion along the last $r$ rows gives $[\gamma_T]F=\Delta_T d_T$,
with the sign included in $\Delta_T$. Hence
\[
                         x_T=\chi(T)d_T .
\]
Every part of a partition into three bases is eligible, and the
invariance just proved gives condition~(2).

By (3) there is an alternating $r$-form on $K^r$, necessarily a
scalar $\mu$ times the determinant, with $\chi(T)d_T=\mu d_T$
on every eligible $T$, so $G=\mu F$. Since $G$ contains at least one
term of $F$ with its original nonzero coefficient, $\mu=1$. Every
partition therefore belongs to $\mathcal C$.
\end{proof}

\section{Common bases and quadratic generation}\label{sec:degrees}

Fix a field $K$. In this section we consider
$\mathsf W_j$ and $\mathsf B_j$ for matroids of a given rank
representable over $K$. To deduce $\mathsf B_j$ from $\mathsf W_j$
we keep the rank fixed. To deduce $\mathsf W_{j+1}$ we use
$\mathsf B_j$ in minors.

\begin{proposition}\label{prop:marked}
For $j\ge3$, $\mathsf W_j$ in rank $r$ over $K$ implies
$\mathsf B_j$ in the same rank over $K$.
\end{proposition}

\begin{proof}
Let $U,x,y$ be as in Theorem~\ref{intro:marked} and let $v_i$
be the representing columns. For $t=x,y$ let $\mathcal S_t$ consist of those $S\subseteq U$
for which $S\cup\{t\}$ is a basis and $U\setminus S$ partitions
into $j-1$ bases. Both families are nonempty. If $S$ belongs
to both, we may use the same partition of $U\setminus S$ for
both marks.

Otherwise the families are disjoint. Replace $x,y$ by a new label
$z$ with $v_z=v_x+v_y$. The rank stays $r$ since $U$ contains
a basis. For every $(r-1)$-set $S\subseteq U$ whose complement
in $U$ partitions into $j-1$ bases, write $v_S$ for its columns
in any fixed order. Then
\[
       \det(v_S,v_z)=\det(v_S,v_x)+\det(v_S,v_y).
\]
At most one summand is nonzero. Thus
$\mathcal S_z=\mathcal S_x\sqcup\mathcal S_y$, with
$\mathcal S_z$ defined in the same way.

Every partition of $U\cup\{z\}$ into $j$ bases now has a type
$x$ or $y$, determined by the basis containing $z$. Both types
occur. By $\mathsf W_j$ some edge joins partitions of different
types. Their common basis avoids $z$, so replacing $z$ by the
appropriate mark at each endpoint gives the required partitions.
\end{proof}

\subsection{The polytope of bases with partitionable complement}

Let $j\ge2$ and let $M$ have rank function $\rho$ and rank $r$.
Suppose $E$ partitions into $j+1$ bases. Call a basis $A$
\emph{complementary} if $E\setminus A$ partitions into $j$ bases.

If two complementary bases differ by a single exchange, their
complements are the two deletions in $\mathsf B_j$ after we
restrict to the union of the complements. A common basis in those
deletions connects partitions containing the two given bases.
The first author used this observation in the proof
of~\cite[Proposition~2.6(2)]{Lason21}. See also
\cite[Proposition~13.15]{Ercan26} for the lifting of paths.
We join complementary bases along the edges of a polytope.
Several elements may change along one edge. We will associate
a sequence of minors to that edge so that in each minor the
complements differ by at most one exchange.

\begin{lemma}[Matroid partition {\cite{Edmonds65}, \cite[Theorem~1c]{EdmondsFulkerson65}}]\label{lem:packing}
Let $M_1,\ldots,M_j$ be matroids on a finite set $S$ with rank
functions $\rho_1,\ldots,\rho_j$. There is a partition
$S=S_1\sqcup\cdots\sqcup S_j$ with $S_i$ independent in $M_i$ for
each $i$ if and only if
\[
       |X|\le\sum_{i=1}^{j}\rho_i(X)\qquad(X\subseteq S).
\]
\end{lemma}

For $p\in\mathbb R^E$ put $p(X)=\sum_{e\in X}p_e$ and write
$\mathbf 1_A$ for the indicator of $A\subseteq E$. Consider
\begin{equation}\label{eq:complementary-polytope}
 Q=\left\{p\in\mathbb R^E:
    p(E)=r,\quad |X|-j\rho(X)\le p(X)\le\rho(X)
           \quad(X\subseteq E)\right\}.
\end{equation}
The upper bounds on singletons and their complements give
$0\le p_e\le1$. The integral points of $Q$ are exactly the
indicators of complementary bases. Indeed, for an integral point
the support $A$ has size and rank $r$, and the lower bounds are
the partition criterion for $E\setminus A$ in $j$ copies of $M$.
The total size $jr$ forces all parts to be bases. Conversely the
required inequalities follow by restricting the bases to $X$.
Each such indicator is a vertex since $Q$ lies in the unit cube.

\begin{lemma}\label{lem:complementary-edges}
Every vertex of $Q$ is integral. Suppose
$\mathbf 1_A,\mathbf 1_C$ are the endpoints of an edge of $Q$ and set
\[
   p=\tfrac12(\mathbf 1_A+\mathbf 1_C),
   \qquad w=\frac{\mathbf 1_E-p}{j}.
\]
In a maximal chain $\varnothing=F_0\subsetneq\cdots\subsetneq F_s=E$
of sets with $w(F_i)=\rho(F_i)$, each block $F_i\setminus F_{i-1}$
meets $A\mathbin{\triangle} C$ either in the empty set or in exactly
one element of $A\setminus C$ and one of $C\setminus A$.
\end{lemma}

\begin{proof}
For any $p\in Q$, both $p$ and $w=(\mathbf 1_E-p)/j$ have total $r$
and are bounded above on every subset by $\rho$. For either vector
$u$, the sets on which $u(X)=\rho(X)$ are closed under intersections
and unions by submodularity of rank and modularity of $u$.
Choose a maximal chain of these tight sets for each vector. Every
tight set $X$ is a union of blocks of its chain. Indeed, for two
successive chain members $F\subsetneq F'$, the tight set
$F\cup(X\cap F')$ equals $F$ or $F'$, as required.

The sum $p(H)$ on every block $H$ is an integer. It is a rank
increment for the $p$-chain and $|H|$ minus $j$ times a rank
increment for the $w$-chain. Form a bipartite multigraph on the
blocks of the two chains. For each fractional coordinate $0<p_e<1$,
join the two blocks containing $e$ by an edge labelled $e$.
Integrality of the block sums rules out vertices of degree one.

If any edge is present, the graph contains a simple even cycle,
possibly a pair of parallel edges. Let $h$ have entries alternately
$1,-1$ on this cycle and zero elsewhere. Since $h$ sums to zero
on every block, it sums to zero on every tight set for $p$ or $w$.
Thus $p\pm\varepsilon h\in Q$ for sufficiently small $\varepsilon>0$.
All tight inequalities remain equalities and the others have positive
slack. In particular every vertex of $Q$ is integral.

At the midpoint of the edge from $\mathbf 1_A$ to $\mathbf 1_C$
the fractional coordinates are exactly $A\mathbin{\triangle}C$.
Since the edge is a face, both perturbations must lie on it.
Hence $h$ is parallel to $\mathbf 1_C-\mathbf 1_A$, so the cycle
uses all of $A\mathbin{\triangle}C$. Each visited block has one
edge of each sign, as claimed.
\end{proof}

\subsection{Lifting an edge to partitions}

\begin{proposition}\label{prop:next-degree}
Let $j\ge2$. If $\mathsf B_j$ holds over $K$ in every positive
rank at most $r$, then $\mathsf W_{j+1}$ holds over $K$ in rank $r$.
\end{proposition}

\begin{proof}
The rank-zero case is immediate. In positive rank choose one basis
in each of two given partitions. The graph of vertices and edges
of $Q$ is connected, so an edge path joins their indicators. By
Lemma~\ref{lem:complementary-edges}, every vertex on the path is
the indicator of a complementary basis.

Consider one edge with endpoints $\mathbf 1_A,\mathbf 1_C$ and take
$w$ and its chain as in the lemma. Write
\[
  H_i=F_i\setminus F_{i-1},\qquad
  M_i=(M|F_i)/F_{i-1},\qquad
  r_i=\rho(F_i)-\rho(F_{i-1}).
\]
Choose partitions of $E\setminus A$ and $E\setminus C$ into $j$
bases each. The average of the $2j$ basis indicators is $w$.
Every one of these bases $R$ has $|R\cap F_i|\le\rho(F_i)$,
with equality on average and hence individually, for every $i$.
Thus $R\cap H_i$ is a basis of $M_i$, since it extends a basis
of $F_{i-1}$ to a basis of $F_i$. Conversely, the union of an
arbitrary choice of a basis of each $M_i$ is a basis of $M$.
This follows up the chain by the contraction rank formula, since
the bases already chosen span $F_{i-1}$ at step $i$.

We now choose a common basis $D_i$ in the two local partitions,
allowing both partitions to be changed. If $A$ and $C$ agree on
$H_i$, use the same local partition on both sides and choose any
one of its $j$ bases. This includes $r_i=0$, when all the local
parts are empty. Otherwise the lemma gives unique labels
$a_i\in H_i\cap(A\setminus C)$ and $c_i\in H_i\cap(C\setminus A)$.
With $U_i=H_i\setminus(A\cup C)$ the two local sets are
\[
  H_i\setminus A=U_i\sqcup\{c_i\},\qquad
  H_i\setminus C=U_i\sqcup\{a_i\}.
\]
Both partition into $j$ bases of $M_i$. In particular $r_i>0$ and
$|U_i|=jr_i-1$. Restrict $M_i$ to $U_i\cup\{a_i,c_i\}$. Its rank
is still $r_i$ and it is represented over $K$, since contraction
takes the quotient by a span and restriction deletes vectors.
Applying $\mathsf B_j$ to this minor gives a basis $D_i\subseteq U_i$
and partitions of both local sets minus $D_i$ into $j-1$ bases.

Put $D=\bigsqcup_i D_i$. On each side order the remaining local
bases arbitrarily in each block and unite those with the same index
across the blocks. The converse just proved makes all these unions,
including $D$, bases of $M$. We obtain two partitions
\[
  E=A\sqcup D\sqcup\bigsqcup_{h=1}^{j-1}R_{A,h}
   =C\sqcup D\sqcup\bigsqcup_{h=1}^{j-1}R_{C,h}.
\]
They share $D$. Between successive edges the two partitions
constructed at the intervening vertex share its complementary basis.
At the ends we similarly attach the prescribed partitions. If the
chosen bases coincide, the prescribed partitions already share a
basis. Suppressing repetitions proves $\mathsf W_{j+1}$.
\end{proof}

\begin{corollary}\label{cor:all-marked}
For each field $K$, the assertions $\mathsf W_j$ and $\mathsf B_j$ hold for every
$j\ge3$ in all ranks over $K$.
\end{corollary}

\begin{proof}
Start with Theorem~\ref{intro:cubic} and apply
Propositions~\ref{prop:marked} and~\ref{prop:next-degree} successively
to pass from $\mathsf W_j$ to $\mathsf B_j$ and then to $\mathsf W_{j+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:marked}]
Choose a common basis by Corollary~\ref{cor:all-marked} and delete
it. Each remaining set still partitions into $j-1$ bases, so the
rank of the restriction is unchanged. Repeat until two bases remain on
each side. This gives $j-2$ common bases.
\end{proof}

The induction works with any fixed upper bound on rank, since we
apply $\mathsf B_j$ only in minors. In fact $\mathsf W_3$ in rank
$R$ suffices for all ranks $r\le R$. Adjoin $R-r$ independent new directions
with three labelled copies of each. Partitions lift by giving each basis one
copy in each new direction, and a path projects to a path after
repetitions are removed.

\begin{proof}[Proof of Theorem~\ref{intro:quadrics}]
The class of matroids representable over $K$ is closed under
deletion and adding parallel elements. By Corollary~\ref{cor:all-marked}
all its nonempty $j$-base graphs are connected for $j\ge3$.
Blasiak's reduction~\cite[Proposition~2.1]{Blasiak08} therefore
gives quadratic generation in positive rank over every field $k$.
In rank zero the map $y_{\varnothing}\mapsto t$ is injective.
\end{proof}

\section{Recovering an alternating form}
\label{sec:coefficient-proof}

In proving Theorem~\ref{thm:coefficient} we will group labels that
cannot occur together in an eligible set (Lemma~\ref{lem:private}).
The argument for a group ranges over the span of its vectors,
so we allow a subspace at each label.

Keep $I,L,n,m$ as in Section~\ref{sec:coefficient-statement}.
At each label $i$ take a linear map $p_i:W_i\to L$ with $W_i$
finite-dimensional. The images $F_i=p_i(W_i)$ represent a
polymatroid with rank function $S\mapsto\dim\bigl(\sum_{i\in S}F_i\bigr)$.
Now $\alpha_i,\beta_i,\gamma_i$ are vectors in $W_i$ whose coordinates
in fixed bases, over all labels and families, are independent
indeterminates over $K$. Form $C$ with columns
$C_i=\binom{p_i(\alpha_i)}{p_i(\beta_i)}$ and define $\Delta_T$ as before.

Call $T$ eligible if $\Delta_T\ne0$. Equivalently, the \emph{generic
columns} $p_i(\alpha_i)$ outside $T$ split into two bases over the
rational function field in the coordinates of $\alpha$. Indeed,
distinct ordered splits have different total degrees in the
coordinates of some $\alpha_i$, and the two determinants of each
split use disjoint labels.

Again suppose some $T$ is eligible. For each $m$-set $T$ take
a multilinear form $X_T$ on $\prod_{i\in T}W_i$ and put
\[
 G(\alpha,\beta,\gamma)=
       \sum_{|T|=m}\Delta_T X_T((\gamma_i)_{i\in T}).
\]
We claim that the three conditions remain equivalent, with (1)
and (2) applied to this $G$ and (3) requiring an alternating
$m$-form $\Omega$ on $L$ such that
\[
 X_T((u_i)_{i\in T})=\Omega((p_i(u_i))_{i\in T})
             \qquad(T\text{ eligible},\ u_i\in W_i).
\]
The vector case takes $W_i=K$, $p_i(t)=tv_i$ and
$X_T((t_i)_{i\in T})=x_T\prod_{i\in T}t_i$.

Identify $\bigwedge^m L^*$ with the alternating $m$-forms on
$L$, where $L^*$ is the dual. For (3)$\Rightarrow$(1) it suffices
by linearity to take $\Omega=\ell_1\wedge\cdots\wedge\ell_m$,
given by $\Omega(v_1,\ldots,v_m)=\det(\ell_i(v_j))$.
Append to $C$ the rows $(\ell_j(p_i(\gamma_i)))_{i\in I}$ for
$1\le j\le m$. Expansion along these rows gives $G$, and either
substitution adds combinations of the first $2n$ rows to them.
Clearly (1) implies (2).

To prove (2)$\Rightarrow$(3) we induct on $m$. Let $A$ be the
matroid of the generic columns. The independent sets of the matroid union
$A\vee A$ are those that split into two independent sets of $A$.
Since some $T$ is eligible, the union has rank $2n$ and the
eligible sets are the bases of the dual matroid $N=(A\vee A)^*$.
Lemma~\ref{lem:stock} describes this matroid in terms of the
images $F_i$. After removing loops, the case $m=1$ follows directly
from matroid partition. We will use its determinant calculation
again in Lemma~\ref{lem:ext-kernel}.

\subsection{Fixing one argument}
For any ordering $(i_1,\ldots,i_m)$ of $T$, let
$X_{i_1,\ldots,i_m}$ denote $X_T$ with arguments in that order,
multiplied by the sign of the permutation from increasing order.
With this convention reordering $I$ changes $G$ only by the
sign of the reordering.

Let $m\ge2$ and let $i$ be a nonloop of $N$. Order $i$
first. Take the part of $G$ linear in $\gamma_i$ and set
$\gamma_i=u\in W_i$ in this part. Only terms with $i\in T$
contribute, and $\Delta_T$ uses neither $\alpha_i$ nor $\beta_i$.
Even after substituting $\gamma+\lambda\alpha$, the part linear
in $\gamma_i$ uses the unshifted argument at $i$. Thus the
identities in (2) pass to the remaining labels.

We obtain the problem of order $m-1$ on the same space $L$.
Its eligible sets are the bases of $N/i$, since some basis of
$A\vee A$ avoids $i$. The prescribed forms are
$X_{i,i_2,\ldots,i_m}(u,-)$, where the dash leaves the remaining
arguments free. There is no extra sign as $i$ moves past $2n$
columns. By induction an alternating $(m-1)$-form
realizes these values. Choose one for each $u$ in a basis of
$W_i$ and extend linearly. This gives
\[
 b_i:W_i\longrightarrow\bigwedge^{m-1}L^*,\qquad
 X_{i,i_2,\ldots,i_m}(u,u_2,\ldots,u_m)
   =b_i(u)(p_{i_2}(u_2),\ldots,p_{i_m}(u_m))
\]
on each basis of $N$ beginning with $i$. For $m\ge3$,
Lemma~\ref{lem:stock} and Theorem~\ref{thm:extension} combine
these local maps into the desired alternating $m$-form.

\paragraph{Removing loops.}
It remains to prove the cases $m=1,2$. We may first discard the
loops of $N$. Let $O$ be their set and put $D=I\setminus O$,
$L'=\sum_{i\in D}F_i$, $s=\dim L'$. As $O$ is a flat of rank zero,
Lemma~\ref{lem:stock} gives $|O|=2(n-s)$. Each eligible $T$ avoids
$O$. In coordinates adapted to $L'$, the two blocks of quotient
rows in $C_{I\setminus T}$ vanish on $D$ and must take all columns
of $O$. They give a common nonzero determinant,
since some $T$ is eligible. Indeed, order $O$ first. Up to a
fixed row sign, each complementary minor for $T\subseteq D$
is the product of this determinant and the corresponding minor
in $L'$. Cancelling the common factor leaves the same problem on
$D$ in $L'$. A form on $L'$ extends to $L$ along any complement.
We may thus assume that $N$ is loopless and again write $I,L,n$.

\subsection{Order one}\label{subsec:order-one}
There are $2n+1$ labels and deleting any one leaves two generic
bases. Set $v_i=p_i(\alpha_i)$ and specialize $\beta_i=t_i\alpha_i$
with independent indeterminates $t_i$. The coefficient of
$\lambda$ vanishes by (2), giving
\begin{equation}\label{eq:one-row}
           \det\begin{bmatrix}v_i\\ t_i v_i\\ X_i(\alpha_i)
                          \end{bmatrix}_{i\in I}=0 .
\end{equation}
We show that this identity alone gives $X_i=\ell\circ p_i$ for a
single $\ell\in L^*$.

Suppose that appending the row $(X_i(\alpha_i))_i$ to
$(v_i)_i$ raises the rank to $n+1$. The augmented and original
lists satisfy Lemma~\ref{lem:packing}. On a proper subset, even
two copies of the original list suffice, by deleting a label outside
that subset. On $I$ the ranks sum to $2n+1$. We can therefore
partition $I$ into a basis of the augmented list and a basis
$J$ of the original list. The coefficient of $\prod_{i\in J}t_i$
in~\eqref{eq:one-row} is the signed product of the two basis
minors, a contradiction.

Thus $X_i(\alpha_i)=\ell(v_i)$ for a unique functional over the
rational function field. For each $i$ we can compute $\ell$ on
a basis avoiding $i$, without the variables at that label. The
intersection of these fields is $K$. Comparing coefficients of
$\alpha_i$ gives $X_i=\ell\circ p_i$. This includes $n=0$, when
\eqref{eq:one-row} simply says $X_i=0$.

\subsection{Order two}
Fixing one argument now gives a functional in the second.
We first reduce to distinct parallel classes, using
Lemma~\ref{lem:private}. For each class $a$ let
\[
 V_a=\sum_{i\in a}F_i,\qquad T_a=V_a\cap\sum_{i\notin a}F_i,
 \qquad V_a=T_a\oplus U_a .
\]
Then
\[
      L=L_0\oplus\bigoplus_a U_a,\qquad L_0=\sum_a T_a,
      \qquad |a|=2h_a+1,\quad h_a=\dim U_a .
\]
The basis values descend to bilinear forms on $V_a\times V_b$
for $a\ne b$. It suffices to realize their restrictions to
$T_a\times T_b$ by an alternating form on $L_0$. For simple
$N$ each class is a singleton and $L_0=L$.

The local maps on the simplification give bilinear forms
$b_a:T_a\times L_0\to K$ with
\[
               b_a(v,w)=-b_b(w,v)
               \qquad(a\ne b,\ v\in T_a,\ w\in T_b).
\]
This identity holds within a class as well. Delete $a$ and any
second class. By Lemmas~\ref{lem:private} and~\ref{lem:stock}
the remaining classes split into two families $P,Q$ whose
images each span $L_0$. For $v,w\in T_a$ write
$v=\sum_{p\in P}v_p$, $w=\sum_{q\in Q}w_q$ in the respective
images. Three interchanges give
\[
 b_a(v,w)=-\sum_q b_q(w_q,v)
          =\sum_{p,q}b_p(v_p,w_q)=-b_a(w,v).
\]
Hence any relation $\sum_a v_a=0$, $v_a\in T_a$, gives
$\sum_a b_a(v_a,-)=0$, since this functional vanishes on each
$T_b$. Thus the $b_a$ induce a skew-symmetric bilinear form
$B$ on $L_0$. It is alternating unless possibly
$\operatorname{char}K=2$ and $L_0\ne0$.

\paragraph{The quadratic coefficient on the simplification.}
Assume $\operatorname{char}K=2$ and put $s=\dim L_0>0$.
In adapted coordinates the $2h_a$ rows of $C$ for $U_a$ are
supported on class $a$.
For $i\in a$ let $w_i$ be their maximal minor
on $a\setminus\{i\}$, taking an empty minor to be $1$. Put
\[
       (u_a,u'_a)=\sum_{i\in a} w_i (p_i(\alpha_i),p_i(\beta_i)).
\]
The cofactor equations give $u_a,u'_a\in T_a$. Expand the vanishing
coefficient of $\lambda^2$ in (2) along the rows belonging to the $U_a$.
Each class uses all but one column in these rows.
The two shifted labels lie in different classes. Summing over
the remaining column of each class gives
\begin{equation}\label{eq:class-diagonal}
   \sum_{\{a,b\}}
     \det\left[\binom{u_c}{u'_c}: c\ne a,b\right] B(u_a,u_b)=0 .
\end{equation}
Indeed, for the shifted classes we sum the cofactors times the
original inputs to the bilinear form on $V_a\times V_b$.
The resulting arguments lie in $T_a,T_b$, where the values
agree with $B$.

The coefficients of $u_a$ as a polynomial in the coordinates of
$\alpha,\beta$ are vectors spanning $T_a$. To see this,
let a functional on $V_a$ annihilate them. Appending its
evaluations on the $p_i(\alpha_i)$, $i\in a$, to the
$2h_a$ rows above gives zero determinant. Specialize
$\beta_i=t_i\alpha_i$. By Lemma~\ref{lem:private} the generic
projections to $U_a$ split into two bases after any single
deletion in $a$. Hence~\eqref{eq:one-row} shows that the
functional factors through projection onto $U_a$, so it
vanishes on $T_a$. Interchanging $\alpha,\beta$ gives the
same spanning assertion for $u'_a$.

The distinct bidegrees $(h_a+1,h_a)$ and $(h_a,h_a+1)$ of
$u_a,u'_a$ in $(\alpha,\beta)$ imply that the coefficient vectors
of the pair span $T_a\oplus T_a$. By multilinearity and the use
of disjoint variables for distinct classes,~\eqref{eq:class-diagonal}
holds for arbitrary such pairs over any extension of $K$.

\paragraph{Vanishing of the diagonal.}
Index the classes by $i$ and fix coordinates on $L_0$. Let
$V=(v_i)_i$ be the matrix of generic columns $v_i\in T_i$ over
their rational function field $K'$. Write $V_S$ for the submatrix
on the columns in $S$ and $r_V(S)$ for its rank.
For a column basis $J$ set $u_i=v_i$ for every
$i$, and $u'_i=v_i$ on $J$, zero elsewhere. In
\eqref{eq:class-diagonal} the second block must use exactly $J$.
Cancelling its determinant gives, with $D$ the complement of $J$,
\begin{equation}\label{eq:diagonal-minor}
       \sum_{\{i,j\}\subseteq D}
           \det V_{D\setminus\{i,j\}}\,B(v_i,v_j)=0 .
\end{equation}
Each pair is counted once. By Lemma~\ref{lem:private} there are
$2s+2$ classes. Hence $H=\ker V$ has dimension $s+2$. We
write $\ell_i$ for the restriction of the $i$-th coordinate to $H$.
The diagonal bilinear form
\[
        \delta(x,y)=\sum_i B(v_i,v_i)x_i y_i
\]
is alternating on $H$, since $\delta(x,x)=B(Vx,Vx)=0$.
For $\ell_J=\bigwedge_{j\in J}\ell_j$, we claim
$\delta\wedge\ell_J=0$. If $\ell_J\ne0$, the common kernel of the
$\ell_j$ for $j\in J$ is a plane in $H$, supported on $D$.
Choose a basis $x,y$ of this plane.
Since the plane is the kernel of $V_D$, this matrix has full row rank.
By Pl\"ucker duality its complementary maximal minors are, up to a
common nonzero scalar, the coordinates
$x_i y_j+x_j y_i$ of $x\wedge y$.
Equation~\eqref{eq:diagonal-minor} kills the sum of the off-diagonal
terms of $B(Vx,Vy)$. It follows that $\delta(x,y)=0$, which proves
the claim. For $\ell_J=0$ it holds automatically.

To conclude that $\delta=0$, it suffices by the perfect exterior
pairing on $H$ to show that the $\ell_J$ for column bases $J$
span $\bigwedge^s H^*$. Apply Lemma~\ref{lem:spanning-test} to the
column matroid of $V$, with local images $K'\ell_i$ in $H^*$.
These images span $H^*$. Deleting any two labels leaves two bases,
so $V$ has no loops or coloops. In particular every proper flat
$F$ omits at least two labels. Deleting two labels outside $F$
gives $|F|\le2r_V(F)$. The subspace of $H$ supported on $F$ has
dimension $|F|-r_V(F)\le r_V(F)$. In degree $s$ each summand in
the annihilator from the lemma requires $r_V(F)+1$ factors in
this subspace. Thus the annihilator is zero, as required.

Now fix $i$ and delete $i$ and any other label. Split the remaining
columns into two bases $P,Q$ and express $v_i$ in each basis.
The resulting relations $x,y\in H$ can be normalized by
$x_i=y_i=1$. Their supports meet only at $i$. Hence
\[
                         B(v_i,v_i)=\delta(x,y)=0 .
\]
This is a polynomial identity in the coordinates of $v_i$,
so the diagonal vanishes on $T_i$. It is additive in characteristic
two, and the $T_i$ span $L_0$. Thus $B$ is alternating.
Lemma~\ref{lem:private} extends it to $L$. This proves the multilinear
criterion and hence Theorem~\ref{thm:coefficient}, subject to
Theorem~\ref{thm:extension}.

\begin{remark}
The quadratic coefficient is necessary in
characteristic two. Take four labels with $L=W_i=K$ and $p_i(t)=t$,
and set $X_{i,j}(u,v)=uv$ for all pairs. Fixing the $\beta$ label
and the unshifted $\gamma$ label in the linear coefficient leaves
two equal contributions, which sum to zero. Fixing the $\beta$
label in the quadratic coefficient leaves three, whose sum is
nonzero. No alternating two-form on a line realizes these data.
\end{remark}

\section{The geometry of complementary minors}
\label{sec:extension}

To see how the local maps of Section~\ref{sec:coefficient-proof} fit
together, suppose $m\ge3$, $W_i=K$ and every $m$-set is eligible.
Define the linear map $V:K^I\to L$ on the coordinate basis $(e_i)$
by $V(e_i)=v_i=p_i(1)$. Write $e_S=(e_j)_{j\in S}$ in increasing order
and let $\Phi$ be the alternating $m$-form on $K^I$ with
$\Phi(e_T)=x_T=X_T(1,\ldots,1)$.
Fix an $(m-1)$-set $S$. For $i\in S$ insert
$(v_k)_{k\in S\setminus\{i\}}$ into $b_i(1)$ and multiply by the
sign of moving $i$ to the front of $S$. This gives $\ell_i\in L^*$ with
$\Phi(e_S,e_j)=\ell_i(v_j)$ for $j\ne i$. For $j\in S\setminus\{i\}$
both sides vanish by alternation. All $\ell_i$ agree since the
vectors outside $S$ contain a basis, by eligibility of any $m$-set
containing $S$. As $|S|\ge2$, the choices of $i$ cover all $j$,
so $\Phi(e_S,-)$ factors through $V$. Thus $\Phi$ vanishes on
$\ker V$ in each slot and descends to the desired form on $L$.

In general we must choose the missing values compatibly. Return
to the maps $p_i:W_i\to L$ with images $F_i$, allowing any finite
label set $I$. Put $V_Y=\sum_{i\in Y}F_i$ for $Y\subseteq I$
and suppose $V_I=L$. Write $R=L^*$ and $D^\perp$ for the
annihilator of a subspace $D$ under the pairing of $L$ with $R$.
For $Y\subseteq I$ set
\[
 R_Y=V_{I\setminus Y}^{\perp}\subseteq R,\qquad
 q_Y=\dim R_Y,\qquad P_Y=R_Y^*=L/V_{I\setminus Y}.
\]
Thus a covector is \emph{supported on} $Y$ if it belongs to
$R_Y$, or equivalently if it vanishes on $F_i$ for every
$i\notin Y$. Write $\pi_Y:L\to P_Y$ for the quotient map.

Let $N$ be a matroid of rank $m$ on $I$ with rank function
$r_N$. In our application
the complement of a basis of $N$ splits into two bases of generic columns.
Each of the latter must use at least $q_Y$ labels of $Y$
to span $P_Y$. Since a basis of $N$ can use $r_N(Y)$ labels
of $Y$, this gives the inequality below. We will also need equality on flats.
\begin{equation}\label{eq:ext-count}
 |Y|\ge r_N(Y)+2q_Y\quad(Y\subseteq I),\qquad
 |F|=r_N(F)+2q_F\quad(F\text{ a flat of }N).
\end{equation}
In particular $|I|=2n+m$. In what follows a point, a line and a
plane mean flats of ranks one, two and three, respectively.

For every ordered basis $(i_1,\ldots,i_m)$ of $N$, prescribe a
multilinear function $X_{i_1,\ldots,i_m}$ on the corresponding
domains. Permuting indices and arguments together is to multiply the
value by the sign of the permutation. We call a linear map
$b_i\colon W_i\to\bigwedge^{m-1}R$ a \emph{local map} at $i$
if on every ordered basis starting at $i$ it satisfies
\begin{equation}\label{eq:ext-slots}
 X_{i,i_2,\ldots,i_m}(v,v_2,\ldots,v_m)
   =b_i(v)(p_{i_2}(v_2),\ldots,p_{i_m}(v_m)).
\end{equation}

\begin{theorem}[Extension from basis values]\label{thm:extension}
Suppose \eqref{eq:ext-count} holds, $m\ge3$, and local maps
exist at every nonloop of $N$. There is an
$\Omega\in\bigwedge^m R$ such that, on every ordered basis,
\[
 X_{i_1,\ldots,i_m}(v_1,\ldots,v_m)
       =\Omega(p_{i_1}(v_1),\ldots,p_{i_m}(v_m)).
\]
If $N$ is simple, the local map at one label may be missing.
\end{theorem}

Only the lists completing $i$ to a basis are used to test $b_i$.
Section~\ref{subsec:ext-positive} describes all forms vanishing on
such lists. In Section~\ref{subsec:ext-zero} we use them to arrange
that every $b_i(v)$ is contraction of the same form by $p_i(v)$.
We first establish some consequences of~\eqref{eq:ext-count}.

\subsection{The counting hypothesis and elementary linear algebra}

Let $A$ again denote the matroid of the generic columns $p_i(\alpha_i)$.

\begin{lemma}[Counting labels]\label{lem:stock}
If $|I|=2n+m$ and $A$ contains two disjoint bases of $L$,
then $N=(A\vee A)^*$ satisfies \eqref{eq:ext-count}. Conversely,
under \eqref{eq:ext-count} the bases of $N$ are exactly the
$m$-sets whose complements split into two such bases.
\end{lemma}
\begin{proof}
Write $r_A$ and $u$ for the rank functions of $A$ and $A\vee A$,
respectively. By the matroid
union theorem~\cite[Theorem~11.3.1]{Oxley11},
\[
 u(O)=\min_{C\subseteq O}\bigl(|O\setminus C|+2r_A(C)\bigr).
\]
We can replace $r_A(C)$ by $\dim V_C$ in this minimum. Indeed,
$r_A(C)\le\dim V_C$, with equality at a minimizing $C$.
For such a $C$, the restriction $A|C$ has no coloop, since
deleting one would decrease the expression by one. Thus each
$p_i(\alpha_i)$ for $i\in C$ lies in the span of the other
columns of $C$. That span is defined over the field omitting
the coordinates of $\alpha_i$. Comparing coefficients modulo the
span shows that it contains the whole image $F_i$.

Taking $O=I\setminus Y$ and $Z=I\setminus C$, we obtain
\[
 |Y|-2n+u(I\setminus Y)=\min_{Z\supseteq Y}(|Z|-2q_Z).
\]
When $u(I)=2n$, the left side is the rank of $Y$ in the dual
union. The right side gives the inequality in~\eqref{eq:ext-count}.
If $Y$ is a flat, no strict superset can attain the minimum,
since it has larger rank. This gives equality on flats.

Conversely, under~\eqref{eq:ext-count} the minimum equals $r_N(Y)$,
as is seen by taking $Z=\operatorname{cl}_N(Y)$, the smallest flat
of $N$ containing $Y$. Taking $Y=\varnothing$ gives $u(I)=2n$,
so the formula identifies
$N$ with $(A\vee A)^*$.
\end{proof}

\paragraph{Restriction and contraction.}
For a flat $H$, we equip $N|H$ with the maps
$\pi_H\circ p_i$ into $P_H$. A set $D\subseteq H$ then supports
the same space $R_D\subseteq R_H$ as before. For $N/H$ we use
the unchanged maps at the outside labels, now with target
$V_{I\setminus H}$. The space supported on $D\subseteq I\setminus H$
is $R_{H\cup D}/R_H$. These descriptions follow by taking
annihilators. Both operations preserve \eqref{eq:ext-count}. For
contraction, subtract the equality at $H$ from the inequality
at $H\cup D$, with equality when $D$ is a flat of $N/H$.
In particular we can remove all loops by contracting the loop flat.

If $N$ is loopless, any set $B$ of at most two labels satisfies
\begin{equation}\label{eq:ext-omit}
 V_{I\setminus(F\cup B)}=V_{I\setminus F}
                   \qquad(F\text{ a flat of }N).
\end{equation}
Indeed, if $B\not\subseteq F$, adding it increases rank by at least
one, so $2(q_{F\cup B}-q_F)\le |B\setminus F|-1\le1$.
For simple $N$ even three omissions leave the images spanning $L$,
by the same inequality at the empty flat, as a triple has rank at
least two.

\begin{lemma}[Relations leaving a spanning set unused]\label{lem:ext-kernel}
Suppose we have $2a+1$ maps to a space $P$ of dimension $a$
whose generic columns split into two bases after any single deletion.
The kernel of addition
$\bigoplus_i W_i\to P$, $x\mapsto\sum_i p_i(x_i)$, is spanned by
tuples $x$ for which the images at the unused labels
$\{i:x_i=0\}$ span $P$. We may also require that they still
span $P$ after excluding one fixed label $b$ from this set.
\end{lemma}
\begin{proof}
Let $\ell_i\in W_i^*$ be such that $\sum_i\ell_i(x_i)$
is nonzero on the kernel. Put $v_i=p_i(\alpha_i)$ and take
independent indeterminates $t_i$. By the criterion~\eqref{eq:one-row}
in Section~\ref{subsec:order-one} we have
\[
         \det\begin{bmatrix}v_i\\ t_i v_i\\ \ell_i(\alpha_i)
                          \end{bmatrix}_{i\in I}\ne0.
\]
Subtracting $t_b$ times the first block from the second shows
that the determinant remains a nonzero polynomial when $t_b=0$.
Thus some coefficient of $\prod_{i\in J}t_i$, $b\notin J$,
is nonzero. It is the signed product of the original minor on
$J$ and the augmented minor on its complement. This product is
multilinear in the $\alpha_i$, so we can make it nonzero by
choosing basis vectors over $K$.

The $a+1$ original columns off $J$ have a nontrivial relation.
Multiplying the chosen inputs by its coefficients and putting
zero on $J$ gives a kernel tuple. The augmented minor shows that
our functional is nonzero on it, and the unused columns on $J$
form a basis. This proves the assertion by duality.
\end{proof}

\paragraph{Passing to parallel classes.}
A basis of $N$ uses at most one label from each parallel class
$a$. Combining the possible representatives gives one argument
in $V_a$, which can have dimension greater than one. Only the
part of $V_a$ also spanned by the other classes enters the
extension problem for the simplification.

\begin{lemma}[Simplification]\label{lem:private}
Assume \eqref{eq:ext-count} and remove loops as above. For each
parallel class $a$ choose a complement $U_a$ of $T_a$ in
$V_a$, where
\[
 T_a=V_a\cap V_{I\setminus a},\qquad
 V_a=T_a\oplus U_a,\qquad L_0=\sum_a T_a .
\]
Then $L=L_0\oplus\bigoplus_a U_a$,
$|a|=2\dim U_a+1$, and the simplification with images $T_a$ in
$L_0$ satisfies \eqref{eq:ext-count}. Each supported dual space
of the simplification is the restriction of the corresponding
supported space on the union of classes. The columns in $a$
projected onto $U_a$ split generically into two bases after each
single deletion in $a$.

For $m\ge2$, given all the local maps, the basis values descend
to multilinear functions on the class spaces $V_a$, with local
maps on those spaces. Any alternating form on $L_0$ realizing
their restrictions to the $T_a$ extends to an alternating form on
$L$ realizing all the original basis values.
\end{lemma}
\begin{proof}
Projection modulo the other classes kills $L_0$ and all other
$U_b$, and is injective on $U_a$. This proves the direct sum.
Thus $R_a=U_a^*$ in this splitting and $L_0=(\sum_aR_a)^\perp$.
For a union $\widehat Y$ of classes $a\in Y$,
\[
 q_{\widehat Y}=\sum_{a\in Y}\dim U_a+
             \operatorname{codim}_{L_0}\sum_{a\notin Y}T_a .
\]
Equality at $a$ gives the class size. Substitution in
\eqref{eq:ext-count} gives the assertion for the simplification.
Supported covectors on $L_0$ extend by zero on the $U_a$.
For the projection claim choose a basis through the deleted label and
split its complement by Lemma~\ref{lem:stock}. Only $a$ supplies
its $U_a$ directions, and exactly $2\dim U_a$ labels are left
in $a$, so each part supplies a projected basis.

For a basis of classes extend the values multilinearly to the direct
sums of their domains by summing over choices of representatives.
Vary the argument in one class $a$, fixing the other arguments
at individual labels. Since $m\ge2$, we may put a label from a
different class first and use its local map. The value in
the varying class $a$ then depends only on the sum
$\sum_{i\in a}p_i(x_i)$, since the same functional evaluates every
representative in that slot. By multilinearity this holds for
arbitrary other inputs. Factoring each slot gives the claimed values
on the $V_a$. A linear section (right inverse) $\sigma_a$ of the addition map
onto $V_a$ gives a local map
$\widetilde b_a(v)=\sum_{i\in a} b_i((\sigma_a(v))_i)$.

To extend a form on $L_0$, it suffices to define its values on
tuples of inputs in the direct summands. Use the given form when
all inputs lie in $L_0$. Give value zero when
a summand $U_a$ occurs twice. Otherwise, when some $U_a$ occurs,
select the least such class in a fixed order, move its argument to
the front with the permutation sign and evaluate $\widetilde b_a$
on the remaining arguments. The selected class is unchanged by
permutation and the trailing form alternates. Thus the rule has the
signed permutation property and vanishes on equal inputs in the
same summand. Expanding two equal arbitrary inputs cancels the
crossed terms in pairs, proving alternation also in characteristic
two. Each block of the expansion on a basis agrees with the data,
as its classes are distinct. A projection onto the nonloop span
extends the result across any removed loops.
\end{proof}

\paragraph{Covectors on lines.}
We will prescribe the projections to the $P_J$ for all lines
simultaneously. The same count will bound the number of incidences
between these lines and their points.

\begin{lemma}\label{lem:ext-lines}
For simple $N$ satisfying \eqref{eq:ext-count}, the sum of the
spaces $R_J$ over the lines $J$ is direct. For any nonempty
family of $b$ distinct lines with union $Y$,
\begin{equation}\label{eq:ext-incidence}
                    \sum_J |J|-|Y|\le2b-r_N(Y)<2b .
\end{equation}
\end{lemma}
\begin{proof}
Suppose the sum is not direct and take a minimal dependent family
of $b\ge2$ lines. Write $Q=\sum_J q_J$ and let $t>0$ be the
dimension of the kernel of addition $\bigoplus_J R_J\to R$.
Projection of that kernel into any one summand is injective by
minimality. Its image is supported on the shared labels of that
line, since every other summand vanishes on its unshared labels.
As $N$ is simple, a singleton supports zero. Thus the shared set
on each line has rank two and size at least $2+2t$ by
\eqref{eq:ext-count}. Each shared label of multiplicity $c\ge2$
contributes $c-1\ge c/2$ to $\sum_J |J|-|Y|$, giving a total
of at least $b(1+t)$. Since $\sum_J |J|=2Q+2b$, we get
\[
 2(Q-t)+3\le |Y|\le2Q+2b-b(1+t)\le2(Q-t)+2.
\]
The lower bound uses $q_Y\ge Q-t$ and $r_N(Y)\ge3$, and the
last inequality uses $(b-2)(t-1)\ge0$. This contradiction proves
directness. Now $q_Y\ge\sum_Jq_J$ gives
\eqref{eq:ext-incidence}.
\end{proof}

\section{Exterior forms tested on spanning lists}
\label{subsec:ext-positive}

An alternating form vanishes on all lists whose labels span $N$
if it is a wedge with too many factors supported on one flat.
We show that every form vanishing on these lists is a sum of such
wedges.

Here $N$ may be any loopless matroid of rank $m\ge1$. We
require only that the images span $L$ and that the set $B$ of
labels omitted from testing satisfy \eqref{eq:ext-omit}. The latter
condition is automatic for $B=\varnothing$. It passes to restriction and contraction as in
Section~\ref{sec:extension}. For restriction
to $H$, adjoin $V_{I\setminus H}$ before projecting to $P_H$.
For contraction by $H$, apply \eqref{eq:ext-omit} to flats
containing $H$.

The labels in $I\setminus B$ are \emph{tested}. A \emph{tested list}
consists of vectors $p_i(v)$ at tested labels. Labels may repeat,
with a separate choice of input at each occurrence.
A list is \emph{spanning} if its labels span
$N$, regardless of the vectors chosen at those labels.

Unless otherwise indicated, sums over flats in the remainder of
the proof use only nonempty proper flats. Lower-case letters such
as $f$ denote the ranks of the corresponding capitals $F$.
Put
\[
 [F]^k_a=\bigwedge^a R_F\wedge\bigwedge^{k-a}R .
\]
This denotes the span of wedges with at least $a$ factors in
$R_F$. We take it to be zero for $a>k$, and use the same
convention for any wedge with a negative exterior degree.

\begin{lemma}[Spanning lists]\label{lem:spanning-test}
For $\ell\ge m$ the annihilator in $\bigwedge^\ell R$ of
the tested spanning lists of length $\ell$ is
\begin{equation}\label{eq:ext-spanning}
                      \sum_F[F]^\ell_{f+1+\ell-m}.
\end{equation}
\end{lemma}

To prove the lemma we will insert a variable vector into a
constant form. This gives a form with linear coefficients. Repeating
the operation in the induction leads to higher polynomial degrees. Put
$X=\bigoplus_{i\notin B}W_i$. For $x=(x_i)\in X$ write
$\operatorname{supp}x=\{i:x_i\ne0\}$. We extend tuples on subsets
of the tested labels by zero. Write $\mathcal P_p(F)$ for homogeneous
polynomials of degree $p$ in the coordinates at tested labels of
$F$, viewed on $X$. A form in $\mathcal P_p(F)\otimes\bigwedge^a R$
has bidegree $(p,a)$, polynomial degree first.
Write $\iota_v\omega=\omega(v,-)$ for contraction in the first
slot and set
\[
 s(x)=\sum_{i\notin B}p_i(x_i),\quad s_F(x)=\pi_F(s(x)),\qquad
 \partial=\iota_{s(x)},\quad \partial_F=\iota_{s_F(x)} .
\]
Thus $\partial^2=0$, and $\partial$ raises polynomial
degree by one and lowers exterior degree by one. The maps $s,s_F$
are onto by \eqref{eq:ext-omit}, and $s_F$ uses only variables
on $F$. We call a form \emph{closed} if its contraction by the
indicated map is zero. All polynomial identities are formal, also
over finite fields.

\begin{lemma}[Correcting a polynomial form]\label{lem:ext-positive}
Let $h\ge1,\ p\ge0,\ k=m-2+h$ and
$A\in\mathcal P_p(I)\otimes\bigwedge^{k+1}R$.
Then
\begin{equation}\label{eq:ext-positive}
 \partial A\in\sum_F \mathcal P_{p+1}(F)\otimes[F]^k_{f-1+h}
 \quad\Longleftrightarrow\quad
 A\in\ker\partial+\sum_F\mathcal P_p(F)\otimes[F]^{k+1}_{f+h}.
\end{equation}
\end{lemma}

We prove both lemmas by induction on rank, starting with
Lemma~\ref{lem:ext-positive} at each rank. Both assertions
allow values in a fixed finite-dimensional space, by taking
coordinates. In rank one there are no nonempty proper flats and
the tested images span, so both assertions hold.

One inclusion in each lemma follows by counting. A spanning list of
length $\ell$ has at least $m-f$ slots off $F$, leaving at
most $f+\ell-m$ for the $f+1+\ell-m$ supported factors
in~\eqref{eq:ext-spanning}. For the reverse implication
in~\eqref{eq:ext-positive}, consider a wedge with $f+h$ factors
distinguished in $R_F$. Contracting a distinguished factor uses
only variables on $F$. Contracting any other, or \emph{free},
factor leaves all $f+h$ distinguished factors. If this introduces
a label $i$ outside $F$, assign the term to
$F\vee i=\operatorname{cl}_N(F\cup\{i\})$, of rank $f+1$.
This flat is proper since a free factor requires $f+h<k+1$.
We also write $F\vee G$ for the closure of a union of flats.

\paragraph{Two linear operations.}
We first isolate the part of a form with a prescribed number of
supported factors. In $\bigwedge^k R$, the quotient of the space
of wedges with at least $a$ factors in a subspace $D\subseteq R$
by the space with at least $a+1$ such factors is
\begin{equation}\label{eq:ext-grade}
 \bigwedge^a D\otimes\bigwedge^{k-a}(R/D).
\end{equation}
It is obtained by restricting the last $k-a$ slots to $D^\perp$.
All distinguished factors must then use the first $a$ slots.
Splitting $R$ along $D$ proves the kernel statement and shows
that one can lift a tensor by wedging its lifted second factor last.
This order gives coefficient $+1$.

We also need to undo a contraction. For either surjection $s$
or $s_F$, the pullbacks of the coordinates of the target are
independent linear forms, hence a regular sequence in the polynomial
ring on the domain. The Koszul differential is contraction by that
surjection and its complex is exact in positive exterior
degree~\cite[Corollary~17.5]{Eisenbud95}. Thus a closed form of
polynomial degree $p>0$ and exterior degree $a>0$ is the
contraction of a form of bidegree $(p-1,a+1)$, which we call a
\emph{primitive}. A closed constant of positive exterior degree
is zero.

\paragraph{Lists completing a fixed set.}
We first deduce a relative form of Lemma~\ref{lem:spanning-test}
from its lower-rank cases. Let $F$ be a flat of rank $f$, possibly
$I$, and work in the projected restriction to $F$. Fix
$\varnothing\ne S\subseteq F$ with closure $C$ of rank $c$.
A list \emph{completes} $S$ if its labels together with $S$
span $F$. For $\ell\ge f-c$, the $\ell$-forms on $P_F$
vanishing on all tested lists completing $S$ form the space
\begin{equation}\label{eq:ext-relative}
 \sum_{C\subseteq E\subsetneq F}
       \bigwedge^{e+1+\ell-f} R_E\wedge\bigwedge^{f-e-1}R_F .
\end{equation}
Here $E$ runs over flats. Each summand vanishes even on completions
using omitted labels, since at least $f-e$ entries must lie off
$E$. If $C=F$, every list completes $S$, so the annihilator is
zero since the tested images span $P_F$.

Suppose $C\ne F$. Decompose $P_F=U\oplus V$, where
$V=\pi_F(V_{F\setminus C})$ is the space for the contraction by
$C$. Thus $U^*=R_C$ and $V^*\simeq R_F/R_C$.
Take the component of a vanishing form in
$\bigwedge^v U^*\otimes\bigwedge^{\ell-v} V^*$.
If $\ell-v<f-c$, this component already belongs to the summand
for $E=C$. Otherwise evaluate it on $v$ arbitrary vectors in
$U$ followed by a tested spanning list in the contraction.
The result is zero, since the first vectors can be expanded in
tested images and the last ones alone complete $S$.
Apply Lemma~\ref{lem:spanning-test} in rank $f-c$ to the second
factor. The terms on the flat $E\setminus C$ of the contraction
have at least
\[
              (e-c)+1+\ell-v-(f-c)=e+1+\ell-f-v
\]
factors in $R_E/R_C$. These lift inside $R_E$ in our splitting,
and the $v$ factors in $R_C$ belong to $R_E$ as well.
This proves~\eqref{eq:ext-relative}.

\subsection{Correction one flat at a time}\label{subsec:correction}

Assume the left side of~\eqref{eq:ext-positive} and write
\[
 D=\partial A=\sum_F D_F,\qquad
 D_F\in\mathcal P_{p+1}(F)\otimes[F]^k_{f-1+h}.
\]
We know $\partial D=0$, while the individual terms need not be
closed. We will correct $A$ so as to remove these terms in order
of increasing rank. In doing so we may introduce terms on larger
flats and terms with one extra supported factor. We set the latter
aside. At the end a truncation of $N$ will allow us to handle all
of them by induction.

We give the argument also for $h=0$, as needed in
Section~\ref{subsec:ext-zero}. In that case $N$ is simple,
the expression starts on flats of rank at least two, and we may
leave untouched all flats containing a fixed line $J_*$.
Otherwise put $J_*=I$, so that no proper flat is left untouched.

\paragraph{The contribution at a flat.}
Consider the next flat $F$ to be treated. Combine all its current
terms in $D_F$ and put
\[
            a=f-1+h\ge1,\qquad b=k-a=m-f-1.
\]
After the $a$ supported factors we have $b$ free factors. If
$g-f$ of them are supported on a larger flat $G\supsetneq F$,
we can already assign the term to $G$. We therefore use the quotient
\begin{equation}\label{eq:ext-Q}
 \mathcal U_F=\sum_{F\subsetneq G\subsetneq I}[G]^b_{g-f},
 \qquad Q_F=\bigwedge^b R/\mathcal U_F .
\end{equation}
When $b>0$, every wedge with a factor in $R_F$ belongs to
$\mathcal U_F$, since $F$ is contained in a proper flat of rank
$f+1$. Thus $Q_F$ is also a quotient of $\bigwedge^b(R/R_F)$.
For $b=0$ it is simply $K$.

Apply~\eqref{eq:ext-grade} with subspace $R_F$, then pass to
$Q_F$ in the second exterior factor. Write the image of $D_F$ as
\[
              d_F\in\mathcal P_{p+1}(F)\otimes
                         \bigwedge^a R_F\otimes Q_F .
\]
The kernel consists of terms of the two kinds described above.
Lifting a summand of $\mathcal U_F$ on $G$ gives at least
$a+g-f=g-1+h$ factors in $R_G$. The kernel in
\eqref{eq:ext-grade} has at least $a+1$ factors in $R_F$.
All lifts can be made linearly, without changing polynomial variables.

\paragraph{Comparing coefficients.}
Fix a monomial of $\partial_F d_F$ and let $S$ be the set of
labels of its variables. We call the monomial \emph{pure} if
it uses one label and \emph{mixed} if it uses at least two.
We claim that its coefficient vanishes on every tested list of length
$\ell=a-1=f-2+h$ completing $S$ in $F$.

Compare this monomial in $\partial D=0$. Insert the original
vectors of the list in the first $\ell$ slots, restrict the last
$b$ slots to $V_{I\setminus F}$, and pass to $Q_F$.
The contribution of $D_F$ is the claimed coefficient evaluated
on the projected list. A contraction of a free factor would leave
$a>\ell$ factors in $R_F$ for the first $\ell$ slots.

Every other contribution has at least $g-2+h$ factors on a
flat $G\supseteq S$. Indeed, contracting a supported factor
loses one, and contracting a free factor may require adjoining
its label and taking closure, raising rank by at most one.
A term set aside with an extra supported factor retains this
extra factor in the count. Write $e=r_N(F\cap G)$. Since
$S\subseteq F\cap G$, at least $f-e$ entries of the completing
list lie off $G$. Thus at least
\[
                   (g-2+h)-(\ell-f+e)=g-e
\]
supported factors must reach the last $b$ slots.
If $G\not\subseteq F$, submodularity gives
$g-e\ge r_N(F\vee G)-f$, so these factors give zero in $Q_F$.
If $F\vee G=I$, their number already exceeds $b$.
If $G\subseteq F$, the term must have been set aside with an
extra factor. Indeed, we have processed all contributing proper subflats of
$F$, none contains $J_*$, and all current terms on $F$
were combined. This forces a factor in $R_F$ into the last
$b$ slots, again giving zero. This proves the claim.

The set $S$ is nonempty since the polynomial degree is $p+2$.
For $h\ge1$ we have $\ell\ge f-r_N(S)$. For $h=0$ the same
holds for every mixed monomial by simplicity.
In these cases~\eqref{eq:ext-relative}
expresses the coefficient as a sum of terms with $e-1+h$ factors
in $R_E$ on proper subflats $E$ of $F$ containing $S$.

\paragraph{Removing the term.}
For $h\ge1$ this is the hypothesis of
Lemma~\ref{lem:ext-positive} on the projected restriction to $F$,
in rank $f<m$, with polynomial degree $p+1$ and values in
$Q_F$. Indeed $a-1=f-2+h$, and the variables in each term
belong to its subflat. Hence $d_F$ is a sum of a closed form
and terms with $e+h$ factors in $R_E$ and variables on
$E\subsetneq F$. For $h=0$ we will obtain this decomposition
in Section~\ref{subsec:ext-zero}.

Take a primitive of the closed part, lift its $Q_F$ factor by a
linear section into $\bigwedge^bR$, and wedge that factor last.
Subtract the result from $A$. It has $a+1=f+h$ factors in
$R_F$, and contracting these cancels the closed part of $d_F$.
Lift the subflat terms by the same section and set them aside,
since they have an extra supported factor. Terms lost on passing
to $d_F$ have already been accounted for. A contraction of a
free factor leaves $f+h$ factors on $F$. Set it aside if its
label $i$ is in $F$, and otherwise assign it to $F\vee i$. This flat is proper since a free factor
requires $b>0$. Thus all terms still to be treated have moved
to larger flats.

\paragraph{Passing to smaller rank.}
Once all flats have been treated except those containing $J_*$,
the contraction of the modified $A$ is a sum of terms with
$f+h$ factors on $F$, or with $f-1+h$ factors if
$F\supseteq J_*$. Take the principal truncation of $N$ on
$J_*$, the ordinary truncation when $J_*=I$
\cite[\S7.3]{Oxley11}. Its rank function is
\[
    r'(Y)=r_N(Y)-\mathbf1_{\{J_*\subseteq\operatorname{cl}_N(Y)\}} .
\]
This matroid has rank $m-1$ and no loops since $r_N(J_*)\ge2$.
Its closure contains the original closure, so each of its flats
is a flat of $N$ and~\eqref{eq:ext-omit} still holds.

Replace each supporting flat $F$ by its closure in the truncation.
The term has at least $r'(F)+h$ supported factors there. A
spanning closure would require $m-1+h=k+1$ such factors in
degree $k$, so only proper flats occur. We can now apply
Lemma~\ref{lem:ext-positive} at rank $m-1$ with shift $h+1$,
since $k=(m-1)-2+(h+1)$. Its corrections on a new flat $G$
have at least $r'(G)+h+1\ge g+h$ factors in $R_G$, as
required in the original matroid. This proves the lemma for
$h\ge1$ and completes the reduction for $h=0$.

\paragraph{Proof of the spanning test.}
To prove Lemma~\ref{lem:spanning-test} in the same rank,
contract an $\ell$-form vanishing on tested spanning lists by
a tested input at $i$. The resulting form vanishes on every
tested completion of $\{i\}$. Apply~\eqref{eq:ext-relative}
with $f=m,\ c=1$ and length $\ell-1$. This gives
$e+\ell-m$ supported factors on flats $E$ containing $i$.
Choose the decompositions linearly on a basis of $W_i$. Summing
over $i$ gives the left side of~\eqref{eq:ext-positive} for the
original constant form with $h=1+\ell-m$. Its closed remainder
is zero by spanning. This proves~\eqref{eq:ext-spanning} and
completes the induction.

\section{Gluing the local alternating forms}
\label{subsec:ext-zero}

We return to~\eqref{eq:ext-count}. First suppose $N$ is simple.
Write $B$ for the labels with no local map. We want to make
\[
                      A(x)=\sum_{i\notin B}b_i(x_i)
\]
closed without changing the prescribed basis values. Its exterior
degree is $m-1$, so we need the correction argument of
Section~\ref{subsec:correction} with $h=0$. Here two difficulties
arise. Interchanging the first two labels of a basis controls only
the mixed coefficients of $\partial A$. Also, on a line we would
need an extension theorem for bilinear forms, where skew-symmetry
alone need not imply alternation.

\subsection{Two assertions for simple matroids}

We prove the following statements together with
Theorem~\ref{thm:extension} by induction on $m$. We identify
the points of a simple matroid with its labels. In each assertion
$B$ denotes its own set of omitted labels, including the exceptions
in $\mathrm T_m$. The spaces $\mathcal P_p(F)$ and the maps
$s,\partial$ use the tested labels $I\setminus B$.

\begin{description}
\item[$\mathrm T_m$] Let $m\ge2$ and
$A\in\bigwedge^{m-1}R$. If at every label except at most two
we have
\begin{equation}\label{eq:ext-T}
 \iota_v A\in\sum_{F\ni i,\ f\ge2}[F]^{m-2}_{f-1}
                           \qquad(v\in F_i),
\end{equation}
then $A\in\sum_F [F]^{m-1}_f$.

\item[$\mathrm P_{m,p}$] Let $m\ge3,\ p\ge1$ and
$A\in\mathcal P_p(I)\otimes\bigwedge^{m-1}R$.
Test all labels, allowing one omission if $m=3$ or $p=1$.
For each mixed monomial in $\partial A$ with label set $S$,
assume its coefficient belongs to
\begin{equation}\label{eq:ext-P}
                         \sum_{F\supseteq S}[F]^{m-2}_{f-1}.
\end{equation}
Then $A\in\ker\partial+
\sum_F\mathcal P_p(F)\otimes[F]^{m-1}_f$.
\end{description}

In rank two, $\mathrm T_2$ holds even with three exceptions.
Indeed, the sum in~\eqref{eq:ext-T} is empty and the remaining
images span $L$ by the observation after~\eqref{eq:ext-omit}.

\paragraph{The linear case is the extension problem.}
For $A(x)=\sum_{i\notin B}b_i(x_i)$, the mixed coefficient at
distinct tested labels $i,j$, evaluated at inputs $v,w$, is
\[
                \iota_{p_j(w)} b_i(v)+\iota_{p_i(v)}b_j(w).
\]
By~\eqref{eq:ext-relative} with $S=\{i,j\}$ and $\ell=m-2$,
condition~\eqref{eq:ext-P} says exactly that this sum vanishes on
every basis completion of the pair. We may test all labels in the
remaining slots. Thus the local maps give consistent signed basis
values, since their trailing slots alternate and each basis has a
tested label. Conversely, local maps for prescribed basis values
satisfy this condition.

Similarly, by~\eqref{eq:ext-relative} with $S=\{i\}$ and
$\ell=m-1$, the linear terms that preserve all basis values when
subtracted from $A$ form precisely
$\sum_F\mathcal P_1(F)\otimes[F]^{m-1}_f$.
By Koszul exactness every closed linear form equals
$\iota_{s(x)}\Omega$ for a constant $\Omega\in\bigwedge^m R$.
This proves the equivalence of $\mathrm P_{m,1}$ with
Theorem~\ref{thm:extension} for simple $N$.

Fix $m\ge3$ and assume the assertions in smaller ranks. We prove
$\mathrm T_m$ and all $\mathrm P_{m,p}$, initially allowing an
omission in the latter only for $m=3$. We will recover the remaining
case $p=1$ by constructing the missing local map at the end.

\paragraph{A test after contracting a point or a line.}
Recall $\mathcal U_F$ and $Q_F$ from~\eqref{eq:ext-Q}. Let
$C$ be a point or a line, of rank $c$, with $m-c\ge2$.
A flat $H$ \emph{covers} $C$ if $H\supsetneq C$ and $r_N(H)=c+1$.
For $t\in\bigwedge^{m-c-1}R$ consider the test
\begin{equation}\label{eq:ext-cover}
    \iota_w t\in\mathcal U_H\qquad
    (w\in V_{H\setminus C}\cap V_{I\setminus H}).
\end{equation}
If it holds at all covers except at most two, or three when
$m-c=2$, then $t\in\mathcal U_C$ and the test holds everywhere.

Indeed, contract $C$ and simplify. The parallel classes of
$N/C$ are the $H\setminus C$, and the simplified images are
the intersections in~\eqref{eq:ext-cover}. By
Lemma~\ref{lem:private} the new space is
$Z=(\sum_H R_H)^\perp$, summing over the covers. A flat
$G\supsetneq C$ now has rank $g-c$ and its supported space is
the restriction of $R_G$. Thus~\eqref{eq:ext-cover} implies
\eqref{eq:ext-T} for $t|_Z$ at the corresponding point, since
$g-r_N(H)=g-c-1$. Apply $\mathrm T_{m-c}$. Its conclusion lifts
to terms with $g-c$ factors on $G$. The kernel of restriction
consists of sums of wedges with a factor in $\sum_H R_H$,
which also belong to $\mathcal U_C$. Thus $t\in\mathcal U_C$.

Conversely, take a term with $g-c$ factors on $G\supsetneq C$.
If $G\supsetneq H$, contraction leaves at least $g-c-1$ factors
there. If $G=H$, the vector $w$ kills $R_H$, so any nonzero
term retains a supported factor and gives zero in $Q_H$. If $H\not\subseteq G$,
then $G\cap H=C$, so $w$ kills $R_G$. All $g-c$ factors
remain on $G\vee H$, of rank $g+1$, again giving zero in
$Q_H$. If $G\vee H=I$, the number of surviving factors
would exceed the exterior degree.

\subsection{Pure coefficients}

Put $D=\partial A$ and $d=p+1$, taking $p=0$ for
$\mathrm T_m$. We need a decomposition
\begin{equation}\label{eq:ext-line-start}
 D=\sum_{F,\ f\ge2}D_F,\qquad
 D_F\in\mathcal P_d(F)\otimes[F]^{m-2}_{f-1}.
\end{equation}
For $\mathrm T_m$ this is just~\eqref{eq:ext-T}, applied on a
basis of each tested domain. For $\mathrm P_{m,p}$, we have it
for mixed monomials by~\eqref{eq:ext-P}. Here $d\ge2$. Write
$D_i(x_i)$ for the pure part, involving only variables at the
tested label $i$. We must show
\begin{equation}\label{eq:ext-pure}
          D_i\in\mathcal P_d(\{i\})\otimes\mathcal U_{\{i\}} .
\end{equation}

Call a line $J$ tested if all its points are tested. For $i\in J$
on a tested line we say that the incidence $(i,J)$ passes if
\begin{equation}\label{eq:ext-inc-test}
     \iota_w D_i\in\mathcal P_d(\{i\})\otimes\mathcal U_J
          \qquad(w\in V_{J\setminus\{i\}}\cap V_{I\setminus J}).
\end{equation}
This is~\eqref{eq:ext-cover} for the coefficients of $D_i$.
If at most two tested incidences at $i$ fail, the test after
contraction gives~\eqref{eq:ext-pure} and every incidence there
passes. Indeed, only in rank three can there be an additional
untested line, the one through $i$ and the omitted point, and
then we allow three exceptions.

Fix a tested line $J$. On tuples $x$ supported in $J$ with
$s_J(x)=0$, the identity
$\partial D=0$ gives
\begin{equation}\label{eq:ext-line-pure}
            \sum_{i\in J}\iota_{s(x)}D_i(x_i)=0
                                      \pmod{\mathcal U_J}.
\end{equation}
Indeed, every mixed coefficient on $J$ is supported by
\eqref{eq:ext-P} on flats containing $J$. On a strict superflat
$G$ a contraction leaves $g-2$ supported factors. On $J$
a supported contraction is zero by $s_J(x)=0$, and a free one
leaves a factor on $J$, killed in $Q_J$ or impossible for
$m=3$.

\paragraph{Propagation along a line.}
Suppose a tested line $J$ has at most two failures, and let $i$
be one of them. The maps at $J\setminus\{i\}$ to $P_J$
satisfy Lemma~\ref{lem:ext-kernel}, since deleting any further
point leaves the complement of a basis of the projected line.
Exclude the other failing point, if any, from the unused spanning
set. For each generating tuple $y$ in the kernel on
$J\setminus\{i\}$, prescribe an arbitrary formal input $x_i=v$.
Use a linear section to complete it to a tuple $x$ with
$s_J(x)=0$, using only unused points where the test passes.
Thus $x,y$ have disjoint label supports. The coefficient of $\lambda^d\mu$ in
\eqref{eq:ext-line-pure} at $\lambda x+\mu y$ gives
\[
           \sum_{k\in\operatorname{supp}x}
                  \iota_{s(y)}D_k(x_k)=0\pmod{\mathcal U_J},
\]
since $d>1$. For each $k\ne i$ occurring here, $s(y)$ lies
in $V_{J\setminus\{k\}}\cap V_{I\setminus J}$, so the term is
zero in the quotient. The remaining equation is independent of
the completion of $v$ and linear in $y$. By generation it holds
on the entire kernel on $J\setminus\{i\}$, whose sums are exactly
$V_{J\setminus\{i\}}\cap V_{I\setminus J}$. Thus $i$ passes
as well. Each tested line with a failure has at least three.

\paragraph{Counting failures.}
If $b>0$ tested lines have failures, there are at least $3b$
failing incidences. At a point with $c>0$ failing incidences we have
$c\ge3$, so this point contributes at least $c-1\ge2c/3$
to the excess $\sum_J|J|-|\bigcup_J J|$ of these lines.
The total is at least $2b$, contradicting~\eqref{eq:ext-incidence}.
Thus~\eqref{eq:ext-pure} holds at every tested point. Splitting
each coefficient among its supporting flats gives the desired
decomposition~\eqref{eq:ext-line-start}.

\subsection{The terms on lines}

We can now treat $\mathrm T_m$ and $\mathrm P_{m,p}$ together.
If two labels are omitted, let $J_*$ be the line joining them
and leave the flats containing it untouched. Otherwise set
$J_*=I$. For each line $J\ne J_*$ we will show that
\[
 d_J\in\mathcal P_d(J)\otimes R_J\otimes Q_J
                 \qquad\text{satisfies}\qquad \partial_J d_J=0,
\]
where $d_J$ is the image of $D_J$ from
Section~\ref{subsec:correction}. This is enough to correct $A$
on $J$ by taking a primitive.

Choose a linear section $\sigma_J:Q_J\to\bigwedge^{m-3}R$.
We may assume that $D_J$ is obtained from $d_J$ by applying
$\sigma_J$ to the last factor and wedging it after the first
exterior factor. Indeed, terms lost in passing to $d_J$ can
be assigned to larger flats as in Section~\ref{subsec:correction}.
Even a term with two factors in $R_J$ may be assigned to any
plane through $J$ if $m\ge4$. For $m=3$ the map has zero kernel.

By the coefficient comparison of Section~\ref{subsec:correction}
the mixed coefficients of $\partial_Jd_J$ vanish, since two
distinct points on $J$ span it. Hence
\[
                 \partial_Jd_J=\sum_{i\in J\setminus B}h_i(x_i),
\]
where each $h_i:W_i\to Q_J$ is homogeneous of degree $q=d+1\ge2$.
This sum vanishes on $\ker s_J$. Fix a tested point $i$ on
$J$. Delete $i$ and the omitted point of $J$, if any,
otherwise $i$ and any other point. The remaining images split
into two families, each spanning $P_J$, by Lemma~\ref{lem:stock}
on the projected restriction. Using linear sections, complete
arbitrary inputs $v,w\in W_i$ to tuples in $\ker s_J$ using
the respective families. Their supports meet only at $i$.
Subtract the equations for these tuples from the equation for
their sum to get $h_i(v+w)=h_i(v)+h_i(w)$ as a polynomial identity.
Thus the pure sum is additive. Since it vanishes on $\ker s_J$,
a linear section of $s_J$ gives a homogeneous polynomial
$\eta_J:P_J\to Q_J$ such that
\[
          \partial_J d_J=\eta_J(s_J(x)).
\]
Put $\widetilde\eta_J=\sigma_J\circ\eta_J:P_J\to\bigwedge^{m-3}R$.

For $m=3$ the polynomials $\eta_J$ are scalar. By
Lemma~\ref{lem:ext-lines} and surjectivity of $s$, the
projections $s_J(x)$ may be prescribed simultaneously by a
linear section. Set them to zero except on a chosen $J\ne J_*$.
The contraction of a term on $J_*$ also vanishes, since its
exterior factor belongs to $R_{J_*}$ when $J_*$ is a line.
Thus $\partial D=0$ gives $\eta_J=0$ for every $J\ne J_*$.

\paragraph{Comparison inside a plane.}
Let $m\ge4$ and fix $J\ne J_*$. Consider the planes
$H\supset J$ with all points of $H\setminus J$ tested.
At most two planes are excluded, one for each omitted point off
$J$. None of the planes considered contains $J_*$.
Use variables $x$ on the tested points of $H$, extending them
by zero elsewhere. Write $[\omega]_{Q_H}$ for the class of $\omega$
modulo $\mathcal U_H$. For $v\in L$ put
\[
 B_H(x)(v)=
  \left[\iota_v\iota_{s(x)}
    \left(D_H+\sum_{J'\subset H} D_{J'}\right)
          \right]_{Q_H},
\]
where the sum runs over the lines of $H$. We have
\begin{align}
 B_H(x)(s(x))&=0,\label{eq:ext-diag}\\
 B_H(x)(v)&=\sum_{J'\subset H}
   [\iota_v\widetilde\eta_{J'}(s_{J'}(x))]_{Q_H}
            \qquad(v\in V_{I\setminus H}).\label{eq:ext-out}
\end{align}
The first identity is alternation. For the second, a factor in
$R_H$ left after both contractions gives zero in $Q_H$.
Since $v$ kills $R_H$, the term $D_H$ with its two supported
factors contributes zero. In a line term the contraction by
$s(x)$ must hit the $R_{J'}$ factor. This gives
$\widetilde\eta_{J'}(s_{J'}(x))$ before the contraction by $v$.

The right side of~\eqref{eq:ext-out} has only pure monomials.
Thus every mixed coefficient of $B_H$, viewed as a $Q_H$-valued
functional of $v$, vanishes on $V_{I\setminus H}$. We claim more.
If the labels $S$ of the monomial span $H$,
the coefficient is zero. If their closure is a line $J'$, the
coefficient is supported on that line, meaning that it vanishes
on $V_{I\setminus J'}$.

To see this, compare the contributions omitted from the definition
of $B_H$ using $\partial D=0$ in \eqref{eq:ext-line-start}
before contraction by $v$. After the first contraction every
such mixed contribution has at least $g-2$ factors on some
flat $G\ne H$ containing $S$, with $g\ge3$. For a term of
rank at least three, a supported contraction loses at most one
factor and a free contraction may enlarge the flat by one rank.
A line outside $H$, including $J_*$ if it is a line, meets $H$ in at
most one point. To contribute a mixed monomial it requires a free
contraction adding a point off the line, leaving one factor on
the resulting plane distinct from $H$.

If $G\supsetneq H$, contraction by any $v$ leaves at least
$g-3$ factors there, zero in $Q_H$ or impossible by degree
for the whole flat. This settles spanning $S$. In the remaining
case $G\cap H=J'$. An argument at a label of $H\setminus J'$
cannot hit a supported factor on $G$. Thus at least $g-2$
factors remain on $G\vee H$, of rank $g+1$ by submodularity
and strict increase. This again gives zero in $Q_H$, with the
same degree observation for the whole join. Combining this
vanishing on $V_{H\setminus J'}$ with that on
$V_{I\setminus H}$ proves the claim.

\paragraph{Isolating one line.}
Put $C=H\setminus J$, $a=q_H-q_J$. The images at $C$
projected to $P_H$ span the $a$-dimensional kernel of
$P_H\to P_J$, and $|C|=2a+1$ by \eqref{eq:ext-count}.
After any single deletion of a point in $C$ the remaining
projected columns in $C$ split generically into two bases of
this kernel. Indeed complete the deleted point by two points on
$J$ to a basis of $H$ and split the complement in $P_H$.
Each part needs at least $q_J$ columns from $J$ to span
$P_J$, with exactly $2q_J$ available. Thus each takes exactly
$a$ members of $C$, independent in the kernel.

By Lemma~\ref{lem:ext-kernel}, the kernel of addition on the
domains of $C$ into this space is generated by tuples $y$
leaving a spanning set of unused labels. For each such $y$,
$s_H(y)=0$, so $s(y)\in V_{I\setminus H}$. Together with
the unused labels of $C$ the tested labels of $J$ span
$P_H$, since they project onto a spanning set of $P_J$.
Lemma~\ref{lem:ext-lines} gives a surjection
$P_H\to\bigoplus_{J'\subset H}P_{J'}$ over the lines of $H$.
Prescribe $s_J(x)=z$ arbitrarily and all other line projections
in $H$ zero. Realize a lift in $P_H$ by a tuple $x$ on
the available labels. Then $x,y$ are disjoint by label.

Substitute $x+\lambda y$ into \eqref{eq:ext-diag}. The linear
coefficient gives
\[
      B_H(x)(s(y))+[\lambda]B_H(x+\lambda y)(s(x))=0 .
\]
The second summand vanishes. Each pure term uses one label, where
either
$x$ or $y$ is zero, so it is constant in $\lambda$ or
divisible by $\lambda^q$ with $q\ge2$. A mixed coefficient is zero or is supported on its
own line $J'$ by the claim. If $J'\ne J$, it kills $s(x)$
by our simultaneous prescription. For $J'=J$ none of its
polynomial labels varies. Now \eqref{eq:ext-out} applied to the
first summand leaves only the projection on $J$. Take $z$ to be a vector of indeterminates, choosing $x$
linearly in $z$. We obtain
\[
              [\iota_{s(y)}\widetilde\eta_J(z)]_{Q_H}=0 .
\]
This identity is linear in $y$ and independent of the chosen
$x$. The sums $s(y)$ of the whole kernel on $C$ range over
$V_{H\setminus J}\cap V_{I\setminus H}$. Thus each coefficient
of $\widetilde\eta_J$ satisfies~\eqref{eq:ext-cover} for the
line $J$, with at most two exceptions. By the test after
contraction it belongs to $\mathcal U_J$. Consequently
$\eta_J=0$, as desired.

\subsection{Completion of the proof}

We apply Section~\ref{subsec:correction} with $h=0$.
At each line $J\ne J_*$ the term $d_J$ is closed, as just
proved. Correcting $J$ leaves the other line terms unchanged,
since each new term is set aside or assigned to a larger flat.
At a remaining flat $F$ of rank $3\le f<m$ not
containing $J_*$, the mixed coefficients of $\partial_F d_F$
satisfy~\eqref{eq:ext-P} by the coefficient comparison. Apply
$\mathrm P_{f,p+1}$ with values in $Q_F$. When $p=0$,
at most one label of $F$ is omitted, as allowed for linear forms.
When $p\ge1$, there are no omissions since the original rank
is at least four. Thus we obtain the closed part and subflat terms
needed for the correction. The truncation step finishes both
assertions, since a closed constant form of positive degree is zero.

The linear case now proves Theorem~\ref{thm:extension} for simple
$N$ with all maps present, and in rank three also with one
missing. For arbitrary $N$ with maps at every nonloop, contract the
loop flat, restricting the trailing forms to the nonloop span.
Pass to the simplification by Lemma~\ref{lem:private}. The simple
case gives a form on the resulting space and the same lemma extends
it to $L$.

Finally, in a simple matroid of rank $m\ge4$, let $i$ lack a
map. Fix its first input $v\in W_i$. The remaining values are
basis values of $N/i$, whose ambient space stays $L$ since
$R_{\{i\}}=0$. At each remaining $j$ a local map is
$w\mapsto-\iota_{p_i(v)}b_j(w)$, by interchanging the first
two positions. The contraction may have parallel classes. The
full assertion at rank $m-1\ge3$ gives an alternating
$(m-1)$-form. Choose such a form for each member of a basis of
$W_i$ and extend linearly to obtain the missing map. The simple
case with all maps present at rank $m$ now applies. By the linear
equivalence this also proves $\mathrm P_{m,1}$ with one omission.
This completes the induction and proves Theorem~\ref{thm:extension}.

\section*{Acknowledgements}
While working on this project, we used the AI models Astra 6.0, 6.1, 6.2, and 6.3.

\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\raggedbottom
\renewcommand{\bibliofont}{\small}

\end{document}